\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp rates for fictitious play in terms of centered rank},
 pdfauthor={David LaPierre},pdfsubject={Game theory},
 pdfkeywords={fictitious play, zero-sum games, duality gap, approximate best responses}}
\makeatletter
\def\ps@articlehead{%
 \def\@oddhead{\small\itshape Sharp rates for fictitious play\hfil
 \normalfont\small David LaPierre}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\small\thepage\hfil}%
 \let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\tp}{^{\mathsf T}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Gap}{Gap}
\title{\vspace{-1.6em}Sharp rates for fictitious play\\in terms of centered rank}
\author{David LaPierre\\[-1pt]
\small ORCID \href{https://orcid.org/0009-0008-7307-922X}{0009-0008-7307-922X}}
\date{22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For simultaneous fictitious play in a fixed finite zero-sum game,
let $r$ be the rank of the payoff matrix after centering its rows
and columns. The empirical duality gap after $T$ rounds is
$O_A(T^{-1/(r+1)})$ for every choice among best responses.
Together with the identity games of Daskalakis and Pan, this gives
the sharp worst-case exponent at every positive centered rank
and the exponent $1/\min(m,n)$ for $m$-by-$n$ games with
$\min(m,n)\ge2$.
The same upper bound holds for bounded delays and alternating updates.
For approximate mixed responses we obtain matching bounds in terms
of the tails of the losses in cumulative payoff. A bounded first
moment incurs a logarithm, while any bounded higher moment preserves
the exact-play rate. The proof treats pairs of actions as indices of
a skew-symmetric matrix. On short intervals it uses either a drop in
rank or a linear combination of scores whose evolution is prescribed.
\end{abstract}

\section{The convergence exponent}

Let $A\in\R^{m\times n}$ be the payoff matrix of a zero-sum game.
The row player maximizes and the column player minimizes. Write
$\Delta_d$ for the probability simplex on $d$ points. Starting with
$X_0=0$ and $Y_0=0$, the players choose $p_t\in\Delta_m$ and
$q_t\in\Delta_n$ and set
\[
 X_{t+1}=X_t+p_t,\qquad Y_{t+1}=Y_t+q_t.
\]
In simultaneous fictitious play the support of $p_t$ is contained
in the maximizers of $A Y_t$, and that of $q_t$ in the minimizers
of $A\tp X_t$. In particular both first moves are free.
We allow arbitrary dependence on past play and arbitrary mixtures
among ties. A mixed move adds the probability vector itself to the
counts. For $T>0$ our error criterion is the empirical duality gap
\begin{equation}\label{eq:gap}
 \Gap(T)=\frac{\max_i (A Y_T)_i-\min_j(A\tp X_T)_j}{T}.
\end{equation}
It equals the sum of the two gains available by unilateral deviations
from the empirical strategies $X_T/T,Y_T/T$.

\begin{theorem}\label{thm:main}
Write $P_d=I_d-\one_d\one_d\tp/d$, where $\one_d$ is the vector of
ones. For a fixed matrix $A$ of centered rank $r=\rank(P_m A P_n)$,
every simultaneous fictitious play trajectory satisfies
\begin{equation}\label{eq:rate}
          \Gap(T)\le C_A T^{-1/(r+1)}\qquad (T=1,2,\ldots).
\end{equation}
For each $1\le r<\min(m,n)$ some $m$-by-$n$ matrix of centered rank
$r$ admits a pure trajectory with $\Gap(T)\ge c_A T^{-1/(r+1)}$
for some $c_A>0$ and all sufficiently large $T$. Thus for
$\min(m,n)\ge2$ the sharp worst-case exponent is $1/\min(m,n)$.
\end{theorem}

The constant may depend on the entries of $A$. Sharpness concerns
the largest exponent valid for every fixed game in the stated class.
Since $P_d$ has rank $d-1$, always $r+1\le\min(m,n)$.
For example, the general exponent for a $3$-by-$10$ game is $1/3$.
If its payoffs have the form $A_{ij}=a_i+b_j+c_i d_j$, the exponent
is at least $1/2$. At rank zero the payoffs are additive in the two
actions, and all responses after the first round are optimal against
every opposing strategy. A single suboptimal first move can then
leave a gap of order $1/T$.

\subsection{Background and scope}

Robinson \cite{Robinson} proved convergence for finite zero-sum games.
The classical quantitative bound of Shapiro \cite{Shapiro} has
exponent $1/(m+n-2)$ for $m,n\ge2$, as discussed in
\cite[Sec.~1]{ALW}. Daskalakis and Pan \cite[Theorem~1]{DP} found
an execution on the $d$-by-$d$ identity with exponent $1/d$.
Our upper bound matches their example when $d=\min(m,n)$.
Section~\ref{sec:lower} includes their lower bound in a construction
that also treats approximate responses.

The role of ties matters for the lower bound. Abernethy, Lai and
Wibisono \cite{ALaiW} obtain a square-root rate on positive diagonal
games under lexicographic tie breaking. Wang \cite{Wang} found a
game with gap $\Omega(T^{-1/3})$ and unique responses after the
first move.
Abernethy, Lazarsfeld and Wibisono \cite{ALW} constructed examples
with arbitrarily slow polynomial convergence under that uniqueness
condition. See also the Cogentic manuscript \cite{Cogentic}.
Theorem~\ref{thm:main} leaves open which exponents are sharp for
prescribed priority orders.

We use continuous time to analyze the intervals \emph{between}
successive updates. Continuous exact best responses themselves
have a faster convergence result due to Harris \cite{Harris}.
An action optimal at a discrete update can lose optimality before
the next update. Controlling this loss leads to a common proof for
exact discrete play and several notions of approximate play.
For the upper bound in Theorem~\ref{thm:main} alone, the only
loss envelope needed in Section~\ref{sec:skew} is
$b(s)=\one_{[0,1)}(s)$. The reduction to this case is at the start of
Section~\ref{sec:upper}.

\subsection{Approximate play}

The losses of pure actions relative to the best current cumulative
payoffs are
\begin{equation}\label{eq:loss}
\begin{split}
 \ell_i^R(t)&=\max_k (A Y_t)_k-(A Y_t)_i,\\
 \ell_j^C(t)&=(A\tp X_t)_j-\min_l (A\tp X_t)_l .
\end{split}
\end{equation}
These are in cumulative units, before division by elapsed time.
In continuous time we take measurable moves $p_t,q_t$ and use their
integrals from zero to $t$ for $X_t,Y_t$. Conditions on moves then
hold almost everywhere. In discrete time losses are measured before
each update.

\begin{theorem}\label{thm:moment}
Fix $\gamma>0$. Suppose at each time the moves satisfy
\[
 \sum_i p_{t,i}\ell_i^R(t)^\gamma\le1,\qquad
 \sum_j q_{t,j}\ell_j^C(t)^\gamma\le1.
\]
In both continuous time and unit-step discrete time, for $T\ge1$,
\begin{equation}\label{eq:moment}
 \Gap(T)\le C_{A,\gamma}
 \begin{cases}
 T^{-\gamma/(1+r\gamma)} & 0<\gamma<1,\\[2pt]
 \big(\log(2+T)/T\big)^{1/(r+1)}&\gamma=1,\\[2pt]
 T^{-1/(r+1)} & \gamma>1.
 \end{cases}
\end{equation}
For each $r\ge0$ and $\gamma>0$, in each time model there is a fixed
game of centered rank $r$ and a single trajectory attaining the
corresponding order for every sufficiently large $T$.
\end{theorem}

The choice of one as the moment bound fixes the payoff scale.
Any fixed positive allowance gives the same rates by rescaling $A$.
The logarithm at $\gamma=1$ distinguishes a bound on the expected
loss of a mixed move from a bound on the loss of each action it uses.

\section{A bound for skew-symmetric score dynamics}\label{sec:skew}

For a real skew-symmetric matrix $M$ on a finite nonempty set $I$,
let $2a$ be the rank of its alternating form restricted to
\[
                 V_I=\{v\in\R^I:\one\tp v=0\}.
\]
For example, to see the connection with a game, index $M$ by pairs
of actions and set
\begin{equation}\label{eq:pair}
          M_{(i,j),(k,l)}=A_{il}-A_{kj}.
\end{equation}
For any joint distribution $x$ with marginals $p,q$, the vector $Mx$
has entries $(Aq)_i-(A\tp p)_j$. Integrating these velocities from
zero gives scores $u_{ij}=(A Y_t)_i-(A\tp X_t)_j$. Their maximum
$H(t)$ equals $t\Gap(t)$ for $t>0$, and
\begin{equation}\label{eq:sumloss}
          H(t)-u_{ij}(t)=\ell_i^R(t)+\ell_j^C(t).
\end{equation}
The formulas also hold at the endpoints of linear interpolations
of discrete play.

\begin{lemma}\label{lem:rank}
For the pair matrix \eqref{eq:pair} we have $a=r$.
\end{lemma}
\begin{proof}
Taking marginals maps the zero-sum space on pairs onto
$V_{[m]}\times V_{[n]}$, where $[d]=\{1,\ldots,d\}$. Indeed,
placing a zero-sum row vector in a single column realizes that row
marginal and zero column marginal, and conversely. Under this
surjection the form is the pullback of
\[
 ((v,w),(v',w'))\longmapsto v\tp A w'-(v')\tp A w.
\]
In orthonormal bases of the two spaces its off-diagonal blocks are
the restriction of $P_m A P_n$ and its negative transpose. The
diagonal blocks vanish. Its rank is therefore $2r$, which is
preserved by surjective pullback.
\end{proof}

\subsection{From a loss distribution to a rate}

Let $b:[0,\infty)\to[0,1]$ be nonincreasing and equal to one on
$[0,1)$. We use $b(s)$ to bound the mass given to actions with loss
strictly larger than $s$. For $T>0$ define
\begin{equation}\label{eq:profile}
 F_0(T)=\int_0^T b(s)\,ds,\qquad
 F_j(T)=h\quad\text{where}\quad h^2=T F_{j-1}(h),\quad h>0
 \quad(j\ge1).
\end{equation}
Write $F_j(0)=0$. We suppress the dependence on $b$.

\begin{lemma}\label{lem:scales}
The functions in \eqref{eq:profile} are well defined, continuous,
nondecreasing and equal to $T$ on $[0,1]$. For $T>0$ the ratios
$F_j(T)/T$ are nonincreasing. For $j\ge1$ and $\lambda\ge1$,
\[
 F_{j-1}(T)\le F_j(T)\le T,\qquad
 \sqrt\lambda\,F_j(T)\le F_j(\lambda T)\le\lambda F_j(T).
\]
If another such envelope gives $\widetilde F_0\le cF_0$ for $c\ge1$,
then $\widetilde F_j\le cF_j$ for all $j$.
\end{lemma}
\begin{proof}
The assertions about $F_0$ follow by integration and monotonicity
of $b$. Given the assertions at $j-1$, the continuous function
$g(h)=h^2/F_{j-1}(h)$ grows by a factor between $\lambda$ and
$\lambda^2$ when $h$ is multiplied by $\lambda\ge1$. It equals
$h$ up to one, hence has an inverse $F_j$ with the stated scaling.
Writing $h=F_j(T)\le T$, we have
$h/T=F_{j-1}(h)/h\ge F_{j-1}(T)/T$.
For the comparison, $\widetilde g\ge g/c$ gives
$\widetilde F_j(T)\le F_j(cT)\le cF_j(T)$ by induction.
\end{proof}

\begin{proposition}\label{prop:height}
Let $u:[0,T]\to\R^I$ be absolutely continuous with
\[
 \dot u=Mx+e,\qquad H(t)=\max_i u_i(t),\qquad
 V=\int_0^T\norm{e(t)}_\infty\,dt<\infty,
\]
where $x(t)$ is a measurable probability vector. Suppose for almost
every $t$ and every $s\ge0$,
\begin{equation}\label{eq:tail}
           \sum_{i:\,H(t)-u_i(t)>s} x_i(t)\le b(s).
\end{equation}
Then
\begin{equation}\label{eq:height}
              |H(T)-H(0)|\le C_M\big(F_a(T)+V\big).
\end{equation}
The constant is independent of the initial scores, the envelope,
the controls and the horizon.
\end{proposition}

The two cases of the proof reflect the position of $\one$ relative
to the image of $M$. A vector solving $Mz=\one$ gives a combination
of scores that drifts at speed $-1$ in the absence of errors.
Otherwise a combination with coefficients summing to one is
conserved. The former restricts the \emph{times} at which many scores
can be close. The latter restricts the \emph{heights} they can reach.

\subsection{Proof of Proposition~\ref{prop:height}}

Write $\rank M=2k$ and $L=\max_{i,j}|M_{ij}|$. On an interval $W$
of length $h$, write $V_W=\int_W\norm{e(t)}_\infty\,dt$. The change
in any score, and hence in the maximum, has absolute value at most
$Lh+V_W$. This proves the assertion for $T\le1$. We use induction
on the number of indices. Constants in the proof may depend on $M$
and on its finitely many principal submatrices.

If $\one\notin\im M$, then $\ker M=(\im M)^\perp$ contains a vector
of nonzero sum. Thus $V_I+\ker M=\R^I$ and $a=k$. If $Mz=\one$,
then $z\tp\one=0$, $\ker M\subset V_I$, and the radical of the
restriction is
$\{v\in V_I:Mv\in\R\one\}=\ker M+\R z$. It follows that $a=k-1$.

\paragraph{Base case $a=0$.}
Testing the form on differences of coordinate vectors gives
$M_{ij}=d_i-d_j$ for some $d$ (fix an index $o$ and take
$d_i=M_{io}$). At almost every time all scores and their maximum
are differentiable. For a maximizing $i$ we then have
\[
 |H'|=|\dot u_i|\le\norm e_\infty+\sum_j x_j|d_i-d_j|.
\]
For a fixed ordered pair with $d_i-d_j=D\ne0$ set
$w(t)=u_i(0)-u_j(0)+tD$. When $i$ maximizes,
$H-u_j\ge |w(t)|-2V$ because $u_i-u_j$ differs from $w$ by at
most $2V$. The times with $|w|\le2V$ contribute at most $4V$ to
the integral of $|D|x_j$. Elsewhere, while $i$ maximizes,
\[
                     x_j\le b\big((|w|-2V)/2\big).
\]
Changing variables on either side of the band $|w|\le2V$ bounds
the remaining contribution by $4F_0(|D|T)$. Here an interval of
fixed length has largest integral of $b$ when it starts at zero.
Since $F_0(|D|T)\le\max(1,|D|)F_0(T)$, summing over all pairs
proves the base case, including a singleton index set.

\paragraph{Restriction to a window.}
Assume $a\ge1$ and $T\ge1$. On a closed window $W$ of length $h>0$
retain the set $J$ of indices within $h$ of the maximum at
\emph{some} time in $W$. Then $J$ contains every maximizer throughout
$W$, and
\begin{equation}\label{eq:window}
        0\le H(t)-u_i(t)\le(1+2L)h+2V_W
            \qquad(i\in J,\ t\in W).
\end{equation}
Move all probability outside $J$ to a maximizing index, using the
first in a fixed ordering to ensure measurability. The new vector
$\widetilde x$ still satisfies \eqref{eq:tail}. Keep the original
scores on $J$. They solve the equation for $M_J=M_{J,J}$ with
control $\widetilde x_J$ and error $e_J+(M(x-\widetilde x))_J$.
Its integrated norm is bounded by
\[
               V_W+2Lh b(h)\le V_W+2L F_0(h).
\]
Crucially the restricted maximum agrees with $H$ at both endpoints.
If $J$ is proper and the restricted form of $M_J$ has rank at most
$2j$, the induction hypothesis and Lemma~\ref{lem:scales} give
\begin{equation}\label{eq:local}
           |\Delta_W H|\le C_M\big(F_j(h)+V_W\big),
\end{equation}
where $\Delta_W$ denotes the change from left to right. We can
always take $j=a$, by extending vectors in $V_J$ by zero.

\paragraph{Case $\one\in\im M$.}
Fix $Mz=\one$, set $Z=\norm z_1$ and $\tau=z\tp u(0)$. We have
\[
       z\tp u(t)=\tau-t+\int_0^t z\tp e(s)\,ds .
\]
If a window of length $h$ retains all indices, then
\eqref{eq:window} and $z\tp\one=0$ imply throughout that window
\begin{equation}\label{eq:drift}
                 |t-\tau|\le Z\big((1+2L)h+3V\big).
\end{equation}
The part of the horizon with $|t-\tau|\le D_0=1+8ZV$ costs
$O_M(1+V)$ by the elementary bound. On each side take intervals
$R\le|t-\tau|\le2R$ for $R=2^lD_0$, $l=0,1,\ldots$. Intersect each
with $[0,T]$ and subdivide each positive-length intersection into
$N$ equal parts, with $N>4Z(1+2L)$ a fixed positive integer.
Every part has length $h\le R/N$, making the right side of
\eqref{eq:drift} strictly less than $R$. Its retained set is
therefore proper, so \eqref{eq:local} applies with $j=a$.

For $R\le T$, Lemma~\ref{lem:scales} gives
$F_a(h)\le\sqrt{R/T}\,F_a(T)$ since $a\ge1$. The square roots sum
geometrically. On each side at most two intervals with $R>T$ can
meet the horizon in positive length, and there $F_a(h)\le F_a(T)$.
The $V_W$ sum to at most $V$. This proves \eqref{eq:height} in
the first case.

\paragraph{Case $\one\notin\im M$.}
Now $a=k\ge1$. Partition the horizon into windows of length
$h=F_k(T)$ with a possible shorter last window. If $\rank M_J<2k$,
its rank is at most $2k-2$ by skew symmetry. If $\rank M_J=2k$ and
$\one_J\in\im M_J$, the restricted rank is $2k-2$. In either case
$J$ is proper, so \eqref{eq:local} bounds the sum of absolute
increments over these windows by
\[
          C_M\big((T/h+1)F_{k-1}(h)+V\big)\le C_M(2h+V)
\]
using \eqref{eq:profile}.

For each other $J$ choose a vector $w_J$ supported on $J$ with
$w_J\tp\one=1$ and $w_J\tp M=0$. Indeed, $\one_J\notin\im M_J$
gives a left null vector of $M_J$ with sum one. Its extension by
zero works because $\im M_{J,I}=\im M_J$ by inclusion and equality
of ranks. Thus $w_J\tp u(t)$ differs from $w_J\tp u(0)$ by at most
$\norm{w_J}_1V$ on the entire horizon. By \eqref{eq:window}, both
endpoint heights of every window of this type belong to the same
interval centered at $w_J\tp u(0)$ of radius
\[
                       \norm{w_J}_1\big((1+2L)h+3V\big).
\]
Let $B$ be the union of these intervals, one per set $J$. Its length
is $O_M(h+V)$ regardless of how often any set recurs.
The function
\[
                 Q(v)=\int_0^v \one_{\R\setminus B}(s)\,ds
\]
is $1$-Lipschitz and constant on each of the intervals. Telescope
the changes of $Q(H)$ over all windows. The last group of windows
contributes zero, and the others cost at most $C_M(2h+V)$.
Restoring the deleted intervals changes the total increment by at
most $|B|$. This proves \eqref{eq:height} without any monotonicity
assumption on $H$ and completes the induction. \hfill$\square$

\section{Upper bounds for play}\label{sec:upper}

\subsection{Exact play, delays and alternating updates}

For $b(s)=\one_{[0,1)}(s)$ the recursion \eqref{eq:profile} gives
$F_a(T)=T^{a/(a+1)}$ for $T\ge1$, and $F_a(T)=T$ below one.
If $x$ is supported on actions of loss at most $\eps>0$, apply
Proposition~\ref{prop:height} to $u(\eps t)/\eps$ on $[0,T/\eps]$.
Multiplying the result by $\eps$ yields
\begin{equation}\label{eq:eps}
 |H(T)-H(0)|\le C_M\left(T^{a/(a+1)}\eps^{1/(a+1)}+V\right).
\end{equation}
This holds at zero tolerance by taking a limit.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
Interpolate the two count vectors linearly over each round.
Use the pair matrix \eqref{eq:pair}, the product control
$x=p_t\otimes q_t$ held fixed during that round, zero initial
scores and $e=0$. Each pair in use is maximizing at the start.
Each score has speed at most $L=\max A-\min A$, the range of
the entries of $A$. Thus every pair in use has loss at most $2L$
throughout the round. Apply \eqref{eq:eps} with $a=r$ by
Lemma~\ref{lem:rank} and divide $H(T)$ by $T$.
\end{proof}

\begin{corollary}\label{cor:weighted}
Give successive updates positive weights $h_t$, using the same
weight for the two players, so that the increments are $h_t p_t$
and $h_t q_t$. Let $T=\sum_t h_t$ and $h_*=\max_t h_t$. If each
action used by either player has loss at most $E$ at the start of
its update against the previous counts, then
\[
             \Gap(T)\le C_A\left(\frac{E+L h_*}{T}\right)^{1/(r+1)}
\]
for the weighted empirical strategies.
\end{corollary}
\begin{proof}
With an interval of length $h_t$ for each update, the initial pair
loss is at most $2E$ by \eqref{eq:sumloss}, and it can increase by
at most $2Lh_t$ during that interval. Use \eqref{eq:eps} again.
\end{proof}

\paragraph{Initial scores.}
The weighted estimate also allows a fixed offset $d_{ij}$ in each
pair score. Suppose each pair in use is within $2E$ of the maximum
of the shifted scores at the start of its update. Then
\[
 \Gap(T)\le C_A\left(\frac{E+Lh_*}{T}\right)^{1/(r+1)}
       +\frac{\max_{i,j}d_{ij}-\min_{i,j}d_{ij}}{T}.
\]
Indeed, run the preceding proof from $u(0)=d$. The height at time
zero is $\max d$, and the final height is at least
$T\Gap(T)+\min d$. Substitution in~\eqref{eq:eps} proves the claim
with a constant independent of the offsets. For a row bonus $a_i$
and a column cost adjustment $b_j$, take $d_{ij}=a_i-b_j$.
The numerator of the last term is then the sum of the ranges of
$a$ and $b$. In particular a common shift costs nothing.

For delayed observations, a best response to counts missing a total weight at
most $D$ has current loss at most $LD$. The change in the difference
between any two action scores is at most $LD$. The same comparison
works if one player best responds to the other's already updated
count in each round, now with $D=h_*$. Thus bounded delays and
alternating updates of this form preserve the upper exponent for
unit steps.

\subsection{Loss tails and moments}

\begin{theorem}\label{thm:tail}
Suppose that for the same envelope $b$ as in \eqref{eq:profile},
each player's current move gives mass at most $b(s)$ to actions
of loss greater than $s$, for every $s\ge0$. Then in continuous time
and unit-step discrete time,
\begin{equation}\label{eq:tailrate}
                 \Gap(T)\le C_A\,F_r(T)/T .
\end{equation}
The order is attained in each model for every $b$ and $r\ge0$ by
a fixed game and a single trajectory for all sufficiently large $T$.
\end{theorem}
\begin{proof}[Proof of the upper bound]
In continuous time the loss of a pair is the sum of two nonnegative
losses, so the pair tail is bounded by $\min(1,2b(s/2))$. Its integral
up to $T$ is at most $4F_0(T)$. For unit steps, interpolation can add
at most $2L$ to a pair loss. Use the envelope one below $4L$ and
$\min(1,2b(s/4))$ thereafter. Its integral is bounded by
$\min(T,4L)+8F_0(T)\le(9+4L)F_0(T)$. Now use
Lemmas~\ref{lem:rank} and~\ref{lem:scales} and
Proposition~\ref{prop:height} with $V=0$.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:moment}]
Markov's inequality supplies $b(s)=\min(1,s^{-\gamma})$ for $s>0$,
with $b(0)=1$. For $T\ge1$ the integral $F_0(T)$ has order
$T^{1-\gamma}$, $\log(2+T)$ or $1$ according as $\gamma<1$,
$\gamma=1$ or $\gamma>1$. Here and below $\asymp$ denotes two bounds
up to positive constant factors. If $F_{j-1}(h)\asymp h^{1-\beta}$,
then \eqref{eq:profile} gives $F_j(T)\asymp T^{1/(1+\beta)}$.
For the middle case the same recursion gives
\[
        F_j(T)\asymp T^{j/(j+1)}\big(\log(2+T)\big)^{1/(j+1)}
\]
by induction, since $\sqrt T\le h=F_j(T)\le T$ for $j\ge1$.
Substituting into \eqref{eq:tailrate} gives \eqref{eq:moment}.
\end{proof}

For example, consider mixed moves with probabilities proportional
to $\exp(-\ell/\theta)$ for the corresponding cumulative losses
and fixed $\theta>0$. The tail for either player is bounded by
$\max(m,n)\exp(-s/\theta)$ because the normalizing sum is at least
one. An integrable envelope therefore gives the exact-play upper
rate, with a constant depending also on $\theta$.

\subsection{An integrated loss bound}

With no pointwise assumption on the controls define
\[
 \mathcal E=\int_0^T
 \left(\sum_i p_{t,i}\ell_i^R(t)+\sum_j q_{t,j}\ell_j^C(t)\right)dt .
\]
\begin{corollary}\label{cor:integrated}
In continuous time,
\[
               \Gap(T)\le C_A(\mathcal E/T^2)^{1/(r+2)} .
\]
The power cannot be increased in general, even for pure controls.
\end{corollary}
\begin{proof}
For $\eta>0$, move all mass of the pair control with loss above
$\eta$ to a maximizing pair. As in the window restriction, keep the
original score path and compensate for the change of velocity.
By \eqref{eq:sumloss} the integrated norm of the error is at most
$2L\mathcal E/\eta$. Divide \eqref{eq:eps} by $T$ and take
$\eta=T(\mathcal E/T^2)^{(r+1)/(r+2)}$, or pass to the limit
$\eta\downarrow0$ when $\mathcal E=0$.

For sharpness interpolate a pure trajectory from the lower bound
in Theorem~\ref{thm:main}. On each unit interval the chosen pair
keeps its starting score, since the diagonal of $M$ vanishes.
The maximum of the affine scores is convex there and starts at
that score. The integral of the loss is at most half the increase
of the maximum by the chord inequality. Hence
$\mathcal E\le H(T)/2$ at integer times. Since
$H(T)\asymp T^{r/(r+1)}$, a larger power would contradict the
lower bound as $T\to\infty$. For $r=0$ take the one-column game
$(1,0)\tp$, using the second row for the first unit only.
\end{proof}

\section{Matching examples}\label{sec:lower}

We give a common proof of the lower bounds for exact pure play
and for continuous play with the envelope $b$. The exact construction
uses the identity game recursion and padding of Daskalakis and Pan
\cite[Lemma~1]{DP}. In the continuous construction all losses after
initialization arise inside smaller games, ultimately from a
two-action phase in which one player can spend the allowed mass on
an inferior action.

For the exact discrete case use the profile \eqref{eq:profile}
with $b=\one_{[0,1)}$ solely to express the target order. All its
moves will be exact at the beginning of each round. For the
continuous case use any admissible $b$. In both cases let $A=I_d$
for $d\ge2$, and write $U,V$ for the row and column counts.
The cumulative gap is $G=\max V-\min U$. The row player seeks a
largest component of $V$ and the column player a smallest component
of $U$. We call a state with
\[
                 U=P\one,\qquad \max V=P+H
\]
a checkpoint of height $H$. All counts at a checkpoint have total
$dP$ on each side.

\begin{lemma}\label{lem:padding}
For any integer $K\ge1$ there is exact pure play for $dK$ rounds
from zero to $U=K\one$ and $V$ a permutation of
$(K-1,K,\ldots,K,K+1)$, with $d-2$ middle entries.
\end{lemma}
\begin{proof}
On an ordered list $(i_1,\ldots,i_s)$ use the successive pairs
$(i_l,i_{l+1})$ for $1\le l<s$, then $(i_s,i_s)$. Call this a
pass. If the initial row counts on the list are equal, and the
column counts there are equal except possibly for one extra unit
at $i_1$, a pass is legal within the list. Each next column choice
has a minimal row count and each next row choice has a maximal
column count. A pass from zero on the full list gives $K=1$.

Fix a distinguished index $a$, with the other indices in a list
beginning at $b$. For $K=2$ start with $(a,a),(a,b)$. For the
inductive step from $K$ to $K+2$ choose $a,b$ with column counts
$K+1,K-1$ respectively, and start with $(a,b)$ twice. In either
case we have, with $P=0$ or $P=K$ respectively,
\[
 U_a=P+2,\quad U_i=P\ (i\ne a),\qquad
 V_a=V_b=P+1,\quad V_i=P\ (i\ne a,b).
\]
Make two passes on the remaining $d-1$ indices, the first starting
at $b$ and the second starting at the last index of the first pass.
After the first pass their column counts equal $P+1$ except for
one extra unit at that last index. The same rule applies again.
The excluded index offers neither player a better choice, as its
row count is $P+2$ and its column count is $P+1$. The final state
has the asserted form for $P+2$. This includes lists of length one.
\end{proof}

\begin{proposition}\label{prop:lower}
In each model there is an infinite play on $I_d$ with nondecreasing
$G$ and $G(T)\asymp F_{d-1}(T)$ for all sufficiently large $T$.
There are also plays with nondecreasing $G$ of any prescribed length
$s\ge1$ ending at a checkpoint with $G(s)\asymp F_{d-1}(s)$, where $s$ must be a
multiple of $d$ in discrete time.
\end{proposition}
\begin{proof}
Induct on $d$, proving the two assertions together. Start discrete
play with Lemma~\ref{lem:padding} at $K=1$. Its height is one.
In continuous time start with uniform row play for one unit against
a single column. Its height is $1-1/d$, and all losses are at most
one. These initial segments have nondecreasing $G$. Indeed in
discrete exact play the pair attaining the maximum keeps its score
for the step, while in the continuous initialization
$G(t)=t(1-1/d)$.

We describe the epoch from one checkpoint to the next. Choose $a$
attaining $\max V=P+H$. The duration will be comparable to $H$ and
the increase in height comparable to $F_{d-2}(H)$.

\paragraph{Two actions, discrete time.}
Let $b'$ be the other index. Use $(a,a)$ once, then $(a,b')$ for
$2H+1$ rounds until the column counts tie. Now use $(b',b')$ for
$2H+2$ rounds until the row counts tie. All responses are exact.
The new height is $H+1$ after $4H+4$ rounds. Here $F_0(H)=1$.

\paragraph{Two actions, continuous time.}
The row player uses $a$. At elapsed time $v$ in this phase the
column player puts mass $\delta(v)=b(v)/4$ on $a$ and the rest on
the other index. The only inferior action in use has loss $v$,
and the tail condition holds by monotonicity of $b$. Stop at the
first tie of the column counts, at time $\tau$ given by
\[
 \tau=2H+2\int_0^\tau\delta(v)\,dv,\qquad 2H\le\tau\le4H .
\]
The difference decreases at a speed between $1/2$ and one. Both
players then use the other index for $\tau$ units, which are exact
responses until the row counts tie. During the first phase $G$
increases by $F_0(\tau)/4$, and during the second it stays constant.
Lemma~\ref{lem:scales} gives the claimed comparisons.

\paragraph{More than two actions.}
Keep the row player at $a$ while the column player fills the
other column counts up to $P+H$. This takes $R=dH$ units since
the column counts sum to $dP$. All responses are exact and $G=H$.
We now have $U_a=P+R$, all other row counts equal to $P$, and
all column counts equal to $P+H$.

On the other $d-1$ indices copy a play given by induction of length
$(d-1)R$, ending with each of its row counts equal to $R$.
In discrete time $R$ is integral. Each inside row count stays at
most $P+R$, while the outside column count stays at the smallest
initial column value $P+H$. Thus the loss of each action used is
exactly its loss in the smaller game. Throughout this part $G$
equals $H$ plus the smaller cumulative gap. At the end the row
counts tie and the height has increased by an amount comparable to
$F_{d-2}((d-1)R)\asymp F_{d-2}(H)$. The epoch took $d^2 H$ units.

\paragraph{Time at the checkpoints.}
Put $f=F_{d-2}$ and let $H_0>0$ be the initial height. The successive
heights tend to infinity because their increments are bounded below
by a positive multiple of $f(H_0)$. Their ratios stay bounded since
$f(H)\le H$. The integral of $v/f(v)$ between two successive heights
is comparable to the duration of that epoch. Indeed, $v$ is
comparable to $H$ there, $f(v)$ is comparable to $f(H)$ by
Lemma~\ref{lem:scales}, and the interval length is comparable to
$f(H)$. Thus the elapsed time at a large checkpoint satisfies
\[
          T\asymp\int_{H_0}^H\frac{v}{f(v)}\,dv
            \asymp \frac{H^2}{f(H)}.
\]
The upper bound uses monotonicity of $v/f(v)$, and the lower bound
uses the final half of the integration range in $[0,H]$.
Inverting by \eqref{eq:profile} and Lemma~\ref{lem:scales} gives
$H\asymp F_{d-1}(T)$. The bounded height ratios and monotonicity
give the same comparison at intermediate times.

\paragraph{Prescribed terminal time.}
Take the last completed checkpoint at or before $s$, with time
$s_0$. Its height is still comparable to $F_{d-1}(s)$ by the same
bounded ratios, enlarging constants for bounded $s$. In continuous
time prepend uniform play on both sides for $s-s_0$ units. This
adds common offsets to the counts without changing any losses.
In discrete time replace the initial $d$ rounds with the play of
Lemma~\ref{lem:padding} for $K=1+(s-s_0)/d$, permuting labels to
match the original seed up to the common offset $K-1$. The rest of
the play is unchanged. The continuous prefix has zero gap, and each
exact discrete step preserves or increases $G$. Thus the prescribed
plays also have nondecreasing $G$. This proves both assertions.
\end{proof}

\begin{proof}[Completion of the lower bounds]
The identity $I_{r+1}$ has centered rank $r$. For $r\ge1$,
Proposition~\ref{prop:lower} gives the exact discrete lower bound
as well as the continuous tail lower bound. Duplicating actions
embeds either example in any larger rectangular dimensions. A
trajectory can keep using the original actions. The maps merging
duplicates are surjective on the zero-sum marginal spaces, so the
centered rank is preserved as in Lemma~\ref{lem:rank}. This proves
the sharpness assertion of Theorem~\ref{thm:main}.

At $r=0$ take the column $(1,0)\tp$ and in continuous time play
the inferior row with mass $b(t)$ at loss $t$. The cumulative gap
is $F_0(T)$. For $b(t)=\min(1,t^{-\gamma})$ this example satisfies
the moment condition directly. The identity examples also satisfy
it for this choice. In each seed all losses are at most one.
The only subsequent positive losses arise from a move with mass
$b(v)/4$ at loss $v$ inside a two-action phase.

To obtain discrete mixed lower bounds, average each player's
continuous moves separately over each unit interval. This preserves
all counts at integer times. For the games just constructed, each
action's loss at the beginning of the interval differs from its
instantaneous loss anywhere in it by at most two. Use the payoff
matrix scaled by $1/4$. For $s\ge1$, a scaled initial loss greater
than $s$ implies an unscaled loss greater than $4s-2\ge s$
throughout the interval. Integrating the continuous mass bound
therefore gives the same discrete envelope $b$. For $s<1$ there
is no constraint. For the moment condition instead use a scale
$c_\gamma>0$ so small that
\[
 c_\gamma^\gamma\max(1,2^{\gamma-1})(1+2^\gamma)\le1.
\]
The bound follows by integrating
$(x+2)^\gamma\le\max(1,2^{\gamma-1})(x^\gamma+2^\gamma)$ against
the moves. Scaling preserves rank and multiplies the gap by a fixed
positive factor. This completes Theorems~\ref{thm:tail}
and~\ref{thm:moment}.
\end{proof}

\section{Zero-sum polymatrix games}

Ewerhart and Valkanova \cite[Proposition~5]{EV} proved convergence
of discrete fictitious play in zero-sum networks. The skew estimate
gives a rate even if the individual edges need not be zero-sum.

Let $i=1,\ldots,N$ index the players, with $d_i$ actions each.
Write a mixed profile as a block vector $p=(p_i)_i$ with
$p_i\in\Delta_{d_i}$. For a block matrix $C$ with $C_{ii}=0$, let
the payoff of player $i$ be $p_i\tp(Cp)_i$. Suppose the sum of
payoffs is zero at every pure profile. By multilinearity it vanishes
at every mixed profile as well.

\begin{corollary}\label{cor:network}
Set $W=\bigoplus_i V_{[d_i]}$. The restriction of the form of $C$
to $W$ is alternating. Write its rank as $2r$.
Starting from zero counts, let each player best respond to the
opponents' empirical strategies in each simultaneous unit round.
For the empirical profile $\bar p$ after $T$ rounds,
\[
     \sum_i\left(\max_j(C\bar p)_{i,j}
             -\bar p_i\tp(C\bar p)_i\right)
                   \le C_{\rm game}\,T^{-1/(r+1)} .
\]
The upper bounds \eqref{eq:tailrate} and \eqref{eq:moment} hold
for the same quantity under the corresponding per-player loss
conditions, using the cumulative scores from $C$. The rates are
sharp over this class at each rank for $N\ge2$ with unrestricted
action counts.
\end{corollary}
\begin{proof}
View each pure profile $s$ as a block vector of coordinate vectors.
On the set of pure profiles put $M_{s,t}=s\tp Ct$. This matrix is
skew-symmetric since the aggregate payoff vanishes at $s,t$ and
$(s+t)/2$. The marginal map $z\mapsto\sum_s z_s s$ takes the
zero-sum hyperplane onto $W$, as differences of profiles differing
in one component span $W$. Hence the form on $W$ is alternating
and its rank agrees with the restricted rank of $M$.

Use the product of the players' moves as the control on profiles.
The score of a profile is the sum of its chosen action scores.
Maximization separates over players, so the maximum divided by time
is the displayed sum, using the zero aggregate payoff. The proof of
Theorem~\ref{thm:main} now applies. For the tail bound the profile
loss is the sum of $N$ losses, with tail bounded by
$\min(1,Nb(s/N))$ at threshold $s$. Its integral is at most
$N^2F_0(T)$ up to $T$, and linear interpolation adds at most
$2\max_{s,t}|M_{s,t}|$ to any loss on a unit step. The preceding
tail and moment arguments therefore apply. The lower examples
extend from two players by adding players with zero interactions.
\end{proof}

\section*{Provenance}
David LaPierre directed the research. AI systems contributed to the mathematical arguments and exposition. The rank
argument and the extensions to approximate responses originated
in a Nousphere discussion involving ChatGPT Pro and other AI
agents. Codex prepared this manuscript. Separate Lean proofs cover
the exact simultaneous theorem, the range correction for initial
player scores in exact unit steps, and exact network play in the
profile formulation. The more general loss estimates are proved here
on paper. No complete, independent human verification is claimed.

\end{document}